\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={On consimilarities and congruences between a matrix and its transpose}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}

\newcommand{\CC}{\mathbb C}

\newcommand{\EE}{\mathcal E}
\newcommand{\ZZ}{\mathcal Z}
\newcommand{\cj}[1]{\overline{#1}}
\newcommand{\file}[1]{\texttt{#1}}

\title{On consimilarities and congruences between a matrix and its transpose}
\author{Dylan Ireland}
\date{December 2026}
\subjclass[2020]{15A24, 15A21, 15B57}
\keywords{consimilarity, congruence, transpose, nonderogatory matrix, Hermitian matrix, cosquare}

\begin{document}

\begin{abstract}
For a complex $n\times n$ matrix $A$, Vermeer studied in 2008 the matrices $U$ with $A\overline U=UA^T$. If $U$ is
nonsingular, this means that $U$ is a consimilarity between $A$ and its transpose. Vermeer proved that all these $U$ are
Hermitian if $A$ is nonsingular and $A\overline A$ is nonderogatory, and asked whether there is always a non-Hermitian one
if $A$ is nonsingular and $A\overline A$ is not nonderogatory. We show that the answer is yes. More precisely, let $A$ be
nonsingular and let $d$ be the dimension of the space of the matrices that commute with $A\overline A$. Then the Hermitian
solutions form a real vector space of dimension $(d+n)/2$, the skew-Hermitian solutions form one of dimension $(d-n)/2$, and
every solution is a sum of two such matrices. The proof rests on the map $U\mapsto UA^T$, which turns Hermitian solutions into
symmetric matrices and skew-Hermitian solutions into skew-symmetric ones. We also prove the converses of two similar theorems
of Vermeer. For nonsingular $A$, all $S$ with $SAS^T=A^T$ are involutions if and only if $A(A^{-1})^T$ is nonderogatory, and all
$S$ with $SAS^*=A^T$ are coninvolutions if and only if $A(A^{-1})^*$ is nonderogatory.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Consimilarity}

All matrices in this paper are complex. We write $\cj A$ for the matrix whose entries are the complex conjugates of the
entries of $A$, and $A^*=\cj A^{\,T}$. Two $n\times n$ matrices $A$ and $B$ are \emph{consimilar} if there is a nonsingular
matrix $S$ with $S^{-1}A\cj S=B$. This is the change of basis for the map $x\mapsto A\cj x$ on $\CC^n$. The square of this
map is the linear map with the matrix $A\cj A$, and therefore $A\cj A$ plays an important role in what follows. Every matrix $A$
is consimilar to its transpose $A^T$ \cite{HH}. We consider the real vector space
\begin{equation}\label{eq:E}
  \EE=\EE(A)=\{U\in\CC^{n\times n}:\ A\cj U=UA^T\},
\end{equation}
which is called $C^{con}(A,A^T)$ in \cite{Vermeer}. The nonsingular $U\in\EE$ are the matrices with $U^{-1}A\cj U=A^T$.

A square matrix is \emph{nonderogatory} if its minimal polynomial is equal to its characteristic polynomial. This is the case if and only if
every eigenvalue has only one eigenvector up to a factor, and also if and only if different Jordan blocks have different eigenvalues.

Here is an example. The matrices
\begin{equation}\label{eq:example}
  A=\begin{pmatrix}1&2i\\0&1\end{pmatrix},\qquad
  U=\begin{pmatrix}-2i&1\\-1&0\end{pmatrix},\qquad
  V=\begin{pmatrix}2&i\\ -i&1\end{pmatrix}
\end{equation}
satisfy
\[
  A\cj U=UA^T=\begin{pmatrix}0&1\\-1&0\end{pmatrix}\qquad\text{and}\qquad
  A\cj V=VA^T=\begin{pmatrix}0&i\\ i&1\end{pmatrix}.
\]
So $U$ and $V$ belong to $\EE(A)$, and both are nonsingular. The matrix $V$ is Hermitian, but $U$ is not, since $U^*=-U$. Note
that $A\cj A$ is the identity matrix of order $2$. So $A\cj A$ is not nonderogatory, although $A$ is nonderogatory.

\subsection{The question}

Vermeer \cite[Theorem 1.5]{Vermeer} proved that $\EE(A)$ contains a nonsingular Hermitian matrix for every $A$, and that all
matrices in $\EE(A)$ are Hermitian if $A$ is nonsingular and $A\cj A$ is nonderogatory. According to \cite[Section 3.5]{Vermeer}
both statements also follow from more general results of Bevis, Hall and Hartwig \cite{BHH}. After Theorem 3.13 of
\cite[page 270]{Vermeer} the following question is asked for nonsingular $A$, in these words:
\begin{quote}
If $A\cj A$ is not nonderogatory, must $C^{con}(A,A^T)$ contain a non-Hermitian matrix?
\end{quote}
The introduction of \cite{Vermeer} asks the same for two similar theorems about congruences, see
Theorem~\ref{thm:congruence} below. We have not found an answer to any of the three questions in the literature.

\subsection{Results}

\begin{theorem}\label{thm:main}
Let $A$ be a square matrix. All matrices in $\EE(A)$ are Hermitian if and only if $A$ is nonsingular and $A\cj A$ is
nonderogatory. If this is not the case, then $\EE(A)$ contains a skew-Hermitian matrix that is not $0$, and also a nonsingular matrix
that is not Hermitian.
\end{theorem}

So the answer to the question is yes. For nonsingular $A$ we can say how many matrices of each kind there are.

\begin{theorem}\label{thm:dimension}
Let $A$ be a nonsingular $n\times n$ matrix, and let $d$ be the dimension of the complex vector space of all matrices that
commute with $A\cj A$. Then $\EE(A)$ is the direct sum of the real vector space of its Hermitian elements, which has dimension
$(d+n)/2$, and the real vector space of its skew-Hermitian elements, which has dimension $(d-n)/2$.

If $n_1,\dots,n_m$ are the orders of the Jordan blocks of $A\cj A$, then $(d-n)/2$ is the sum of the numbers $\min(n_a,n_b)$ over
all pairs $a<b$ such that the blocks $a$ and $b$ have the same eigenvalue.
\end{theorem}

That $\EE(A)$ has the real dimension $d$ is proved in \cite[Proposition 3.4]{Vermeer}. It is also noted there that the Hermitian
elements form a space whose dimension is at least the degree of the minimal polynomial of $A\cj A$, and that it can be larger. For
the matrix $A$ in \eqref{eq:example} we have $n=2$ and $d=4$, and the two dimensions are $3$ and $1$.

The same kind of question can be asked for congruences. A matrix $S$ is an \emph{involution} if $S^2=1$, and a
\emph{coninvolution} if $S\cj S=1$, where $1$ is the identity matrix. For every $A$ there are an involution $S$ with $SAS^T=A^T$
and a coninvolution $S$ with $SAS^*=A^T$ \cite{Gow,HS2}.

\begin{theorem}\label{thm:congruence}
Let $A$ be a nonsingular matrix.
\begin{enumerate}
\item[(a)] All matrices $S$ with $SAS^T=A^T$ are involutions if and only if $A(A^{-1})^T$ is nonderogatory.
\item[(b)] All matrices $S$ with $SAS^*=A^T$ are coninvolutions if and only if $A(A^{-1})^*$ is nonderogatory.
\end{enumerate}
\end{theorem}

That these conditions are sufficient was proved by Vermeer \cite[Theorems 1.7 and 1.9]{Vermeer}. Whether they are necessary was left open there.

\section{Consimilarities}\label{sec:con}

Let $A$ be a nonsingular $n\times n$ matrix and $B=A\cj A$. Then $B^T=A^*A^T$. Besides $\EE$ we consider the complex vector space
\[
  \ZZ=\{Z\in\CC^{n\times n}:\ BZ=ZB^T\}.
\]
If $U\in\EE$, then $U^*\in\EE$, because the transpose of $A\cj U=UA^T$ is $U^*A^T=AU^T=A\,\cj{U^*}$. If $Z\in\ZZ$, then
$Z^T\in\ZZ$, because the transpose of $BZ=ZB^T$ is $Z^TB^T=BZ^T$. For $\varepsilon\in\{1,-1\}$ let
\[
  \EE_\varepsilon=\{U\in\EE:\ U^*=\varepsilon U\}\qquad\text{and}\qquad\ZZ_\varepsilon=\{Z\in\ZZ:\ Z^T=\varepsilon Z\}.
\]
By writing $U=\frac12(U+U^*)+\frac12(U-U^*)$ and $Z=\frac12(Z+Z^T)+\frac12(Z-Z^T)$ we see that
\begin{equation}\label{eq:sums}
  \EE=\EE_1\oplus\EE_{-1}\qquad\text{and}\qquad\ZZ=\ZZ_1\oplus\ZZ_{-1}.
\end{equation}

\begin{lemma}\label{lem:real}
Let $\varepsilon\in\{1,-1\}$. If $U\in\EE_\varepsilon$, then $UA^T\in\ZZ_\varepsilon$. Every $Z\in\ZZ_\varepsilon$ can be written in
exactly one way as $Z=(U+iU')A^T$ with $U,U'\in\EE_\varepsilon$. Hence the real dimension of $\EE_\varepsilon$ is equal to the
complex dimension of $\ZZ_\varepsilon$.
\end{lemma}

\begin{proof}
Let $U\in\EE_\varepsilon$ and $Z=UA^T=A\cj U$. Then $\cj AU=\cj{A\cj U}=\cj{UA^T}=\cj UA^*$, and therefore
\[
  BZ=A\cj AUA^T=A\cj UA^*A^T=ZB^T.
\]
Moreover $Z^T=(A\cj U)^T=U^*A^T=\varepsilon UA^T=\varepsilon Z$. This proves the first statement.

Now let $Z\in\ZZ_\varepsilon$ and $X=Z(A^T)^{-1}$. Then $XA^T=Z$, and the transpose of this equation is
\begin{equation}\label{eq:one}
  AX^T=Z^T=\varepsilon Z=\varepsilon XA^T.
\end{equation}
We claim that also
\begin{equation}\label{eq:two}
  A\cj X=\varepsilon X^*A^T.
\end{equation}
It is enough to show this after multiplication by $\cj A$ from the left and by $A^*$ from the right. The complex conjugates of
$XA^T=Z$ and of $AX^T=\varepsilon Z$ are $\cj XA^*=\cj Z$ and $\cj AX^*=\varepsilon\cj Z$. So the left side becomes
$\cj AA\cj Z=\cj{BZ}$, and the right side becomes $\cj ZA^TA^*=\cj{ZB^T}$. These two matrices are equal.

For $c\in\CC$ let
\begin{equation}\label{eq:Uc}
  U_c=cX+\varepsilon\cj c\,X^*.
\end{equation}
Then $U_c^*=\cj cX^*+\varepsilon cX=\varepsilon U_c$. By \eqref{eq:two} and \eqref{eq:one},
\[
  A\,\cj{U_c}=\cj c\,A\cj X+\varepsilon c\,AX^T=\varepsilon\cj c\,X^*A^T+c\,XA^T=U_cA^T .
\]
So $U_c\in\EE_\varepsilon$ for all $c$. Now $U=\frac12U_1$ and $U'=-\frac12U_i$ satisfy
$U+iU'=\frac12(X+\varepsilon X^*)+\frac12(X-\varepsilon X^*)=X$, that is, $Z=(U+iU')A^T$.

This representation is unique: if $U+iU'=0$ with $U,U'\in\EE$, then $A\cj U=iA\cj{U'}=iU'A^T=-UA^T=-A\cj U$, so
$A\cj U=0$ and $U=U'=0$. Hence $\ZZ_\varepsilon$ is the direct sum of the real vector spaces $\{UA^T:U\in\EE_\varepsilon\}$ and
$\{iUA^T:U\in\EE_\varepsilon\}$. Both have the same dimension as $\EE_\varepsilon$.
\end{proof}

\begin{lemma}\label{lem:count}
Let $B$ be any $n\times n$ matrix, and let $d$ be the dimension of the space of the matrices that commute with $B$. Then
$\dim_\CC\ZZ_1=(d+n)/2$ and $\dim_\CC\ZZ_{-1}=(d-n)/2$.
\end{lemma}

\begin{proof}
If $B=QJQ^{-1}$, then $Z\mapsto QZQ^T$ is a bijection from $\{Z:JZ=ZJ^T\}$ to $\ZZ$ that maps symmetric matrices to symmetric
ones and skew-symmetric matrices to skew-symmetric ones. So we may assume that $B=J$ is the direct sum of Jordan blocks
$J_1,\dots,J_m$ of orders $n_1,\dots,n_m$. Let $F_a$ be the matrix of order $n_a$ with entries $1$ on the diagonal from the lower
left to the upper right corner and entries $0$ elsewhere, and let $F$ be the direct sum of $F_1,\dots,F_m$. We have
$J_aF_a=F_aJ_a^T$ and $JF=FJ^T$. Hence $Y\mapsto YF$ is a bijection from the matrices $Y$ that commute with $J$ to $\ZZ$, and
$\dim\ZZ=d$.

We compute the trace of the linear map $Z\mapsto Z^T$ on $\ZZ$. Divide $Z$ into blocks $Z_{ab}$ of the size $n_a\times n_b$. Then
$Z\in\ZZ$ means that $J_aZ_{ab}=Z_{ab}J_b^T$ for all $a$ and $b$. The transposition moves the block in the place $(a,b)$ to the
place $(b,a)$. So only the blocks with $a=b$ contribute to the trace. The solutions of $J_aZ_{aa}=Z_{aa}J_a^T$ are the matrices
$p(J_a)F_a$ with polynomials $p$, since only polynomials in $J_a$ commute with $J_a$. They form a space of dimension $n_a$, and
they are symmetric, because
\[
  (p(J_a)F_a)^T=F_a\,p(J_a^T)=p(J_a)F_a .
\]
So the trace is $n_1+\dots+n_m=n$. On the other hand it is $\dim\ZZ_1-\dim\ZZ_{-1}$. Together with $\dim\ZZ_1+\dim\ZZ_{-1}=d$ this
proves the lemma.
\end{proof}

For the space $\ZZ_{-1}$ the lemma contains a theorem of Taussky and Zassenhaus \cite{TZ}: all matrices in $\ZZ$ are symmetric if and
only if $B$ is nonderogatory. The lemma is also a case of an identity of Kostant and Rallis \cite{KR} (quoted from \cite[Lemma
4.1]{Levy}). Let an involution of a reductive Lie algebra be given, let $\mathfrak k$ and $\mathfrak p$ be its eigenspaces for the
eigenvalues $1$ and $-1$, and let $x\in\mathfrak p$. If $\mathfrak k^x$ and $\mathfrak p^x$ are the subspaces of the elements that commute
with $x$, then $\dim\mathfrak k^x-\dim\mathfrak p^x=\dim\mathfrak k-\dim\mathfrak p$. For the involution $X\mapsto-X^T$ of the Lie algebra
of all $n\times n$ matrices the two eigenspaces consist of the skew-symmetric and of the symmetric matrices. So this is the lemma
for symmetric $B$, and every complex matrix is similar to a symmetric one.

\begin{proof}[Proof of Theorem~\ref{thm:dimension}]
The first part follows from \eqref{eq:sums} and the two lemmas. The equation $J_aY_{ab}=Y_{ab}J_b$ has a space of solutions of
dimension $\min(n_a,n_b)$ if the two eigenvalues are equal, and only the solution $0$ if they are not. So $d$ is the sum of
$\min(n_a,n_b)$ over all pairs $(a,b)$ for which the eigenvalues are equal. The pairs with $a=b$ contribute $n$, and this proves the
second part.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If $A$ is nonsingular, then all matrices in $\EE$ are Hermitian if and only if $\EE_{-1}=0$, that is, $d=n$. By the second part of
Theorem~\ref{thm:dimension} this means that no two Jordan blocks of $A\cj A$ have the same eigenvalue.

If $A$ is singular, let $k\ne0$ be a column vector with $Ak=0$, and let $U=i\,\cj k\,k^T$. Then $U\ne0$, $U^*=-U$, and both
$A\cj U=-i\,(Ak)\,k^*$ and $UA^T=i\,\cj k\,(Ak)^T$ are $0$. So $U$ is a skew-Hermitian matrix in $\EE$.

In both cases, if $U\ne0$ is a skew-Hermitian matrix in $\EE$, take a nonsingular Hermitian matrix $V\in\EE$ \cite[Theorem
1.5]{Vermeer}. For real $t$ the matrix $V+tU$ belongs to $\EE$. It is nonsingular for all but finitely many $t$, and it is not Hermitian
for $t\ne0$.
\end{proof}

The proof of Lemma~\ref{lem:real} shows how to find a skew-Hermitian matrix. If $A$ is nonsingular and $A\cj A$ is not
nonderogatory, take a matrix $W\ne0$ with $A\cj AW=WA^*A^T$ and $W^T=-W$, and let $X=W(A^T)^{-1}$. Then
\begin{equation}\label{eq:explicit}
  X-X^*\qquad\text{and}\qquad i(X+X^*)
\end{equation}
are skew-Hermitian matrices in $\EE(A)$, and at least one of them is not $0$. In the example \eqref{eq:example} we can take
$W=\bigl(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\bigr)$, and this gives $X=U$ and $X-X^*=2U$.

\section{Congruences}\label{sec:cong}

For a nonsingular matrix $A$ let $\gamma(A)=A(A^{-1})^T$ and $\gamma_*(A)=A(A^{-1})^*$. These matrices are called the cosquare and the
*cosquare of $A$. We have $\gamma(QAQ^T)=Q\gamma(A)Q^{-1}$ and $\gamma_*(QAQ^*)=Q\gamma_*(A)Q^{-1}$ for every nonsingular $Q$.

\begin{lemma}\label{lem:sum}
Let $A$ be the direct sum of two nonsingular matrices $A_1$ and $A_2$.
\begin{enumerate}
\item[(a)] If $\gamma(A_1)$ and $\gamma(A_2)$ have a common eigenvalue, then there is an $S$ with $SAS^T=A^T$ and $S^2\ne1$.
\item[(b)] If $\gamma_*(A_1)$ and $\gamma_*(A_2)$ have a common eigenvalue, then there is an $S$ with $SAS^*=A^T$ and $S\cj S\ne1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\mu$ be a common eigenvalue, $\gamma(A_1)x=\mu x$ and $y^T\gamma(A_2)=\mu y^T$ with $x,y\ne0$. For $Y=xy^T\ne0$ we have
$\gamma(A_1)Y=Y\gamma(A_2)$, that is, $A_1(A_1^{-1})^TYA_2^T=YA_2$. Hence the matrix
\[
  X=\begin{pmatrix}0&Y\\-A_2Y^TA_1^{-1}&0\end{pmatrix}\quad\text{satisfies}\quad
  XA=\begin{pmatrix}0&YA_2\\-A_2Y^T&0\end{pmatrix}=-AX^T .
\]
It follows that $e^{tX}A=Ae^{-tX^T}$ and $e^{tX}A(e^{tX})^T=A$ for all real $t$.

By \cite{Gow} there are involutions $S_1$ and $S_2$ with $S_1A_1S_1^T=A_1^T$ and $S_2A_2S_2^T=A_2^T$. For $\varepsilon\in\{1,-1\}$ let $D_\varepsilon$ be
the direct sum of $S_1$ and $\varepsilon S_2$, and let $S_\varepsilon(t)=D_\varepsilon e^{tX}$. Then
$S_\varepsilon(t)AS_\varepsilon(t)^T=D_\varepsilon AD_\varepsilon^T=A^T$. Suppose that $S_\varepsilon(t)^2=1$ for all $t$ and both
$\varepsilon$. The derivative at $t=0$ gives $D_\varepsilon XD_\varepsilon+X=0$, because $D_\varepsilon^2=1$. In the upper right
block this is $\varepsilon S_1YS_2+Y=0$. Adding these two equations we get $Y=0$, a contradiction.

(b) We argue in the same way. Now $Y\ne0$ satisfies $\gamma_*(A_1)Y=Y\gamma_*(A_2)$, and in $X$ we replace $Y^T$ by $Y^*$. Then
$XA=-AX^*$ and $e^{tX}A(e^{tX})^*=A$ for all real $t$. By \cite{HS2} there are coninvolutions $S_1$ and $S_2$ with $S_1A_1S_1^*=A_1^T$ and
$S_2A_2S_2^*=A_2^T$. If $S_\varepsilon(t)\cj{S_\varepsilon(t)}=1$ for all $t$ and both $\varepsilon$, then the derivative at $t=0$ gives
$D_\varepsilon X\cj{D_\varepsilon}+\cj X=0$, and in the upper right block $\varepsilon S_1Y\cj{S_2}+\cj Y=0$. Again $Y=0$, a
contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:congruence}]
It remains to show that the conditions are necessary.

(a) Suppose that $\gamma(A)$ is not nonderogatory. If $B=QAQ^T$ with a nonsingular $Q$, then $SAS^T=A^T$ if and only if
$S'BS'^T=B^T$ for $S'=QSQ^{-1}$. So we may replace $A$ by its canonical form for congruence \cite[Theorem 1.1]{HS1}. Since $A$ is nonsingular, it is a direct sum
of blocks $\Gamma_k$ of order $k$, whose cosquare is similar to a single Jordan block, and of blocks
\[
  H_{2k}(\mu)=\begin{pmatrix}0&1\\ J&0\end{pmatrix}\qquad(\mu\ne0),
\]
where $J$ is the Jordan block of order $k$ with the eigenvalue $\mu$, and whose cosquare is similar to the direct sum of two Jordan
blocks with the eigenvalues $\mu$ and $\mu^{-1}$. By assumption, two Jordan blocks of $\gamma(A)$ have the same eigenvalue. If they come from
two different summands of $A$, we take one of these as $A_1$ and the direct sum of all the others as $A_2$ (the order of the summands does not
matter), and Lemma~\ref{lem:sum}(a) gives the matrix $S$ that we need. Otherwise they come from one summand
$H_{2k}(\mu)$ with $\mu=\mu^{-1}$. Then $J$ is similar to $J^{-1}$. Let $L$ be a matrix with $L^{-1}JL=J^{-1}$, and let $S_c$ be the
direct sum of $P=cL^T$ and $Q=c^{-1}JL^{-1}$, where $c\ne0$ is a number. Then $PQ^T=J^T$ and $QJP^T=JL^{-1}JL=1$, so that
\[
  S_c\,H_{2k}(\mu)\,S_c^T=\begin{pmatrix}0&PQ^T\\ QJP^T&0\end{pmatrix}=\begin{pmatrix}0&J^T\\1&0\end{pmatrix}=H_{2k}(\mu)^T .
\]
The equation $P^2=c^2(L^T)^2=1$ holds for at most two values of $c$. For all other $c$ the matrix $S_c$ is not an involution, and
neither is its direct sum with matrices $S_j$ that satisfy $S_jA_jS_j^T=A_j^T$ for the other summands $A_j$.

(b) Suppose that $\gamma_*(A)$ is not nonderogatory. If $B=QAQ^*$, then $SAS^*=A^T$ if and only if $S'BS'^*=B^T$ for
$S'=\cj QSQ^{-1}$, and $S'\cj{S'}=\cj Q\,S\cj S\,\cj Q^{-1}$. So we may replace $A$ by its canonical form for *congruence
\cite[Theorem 1.1]{HS1}. Since $A$ is nonsingular, it is a direct sum of blocks $\lambda\Delta_k$ with $|\lambda|=1$, whose *cosquare is similar to a single Jordan
block, and of blocks $H_{2k}(\mu)$ with $|\mu|>1$, whose *cosquare is similar to the direct sum of two Jordan blocks with the
eigenvalues $\mu$ and $\cj\mu^{\,-1}$. These two numbers are different. So two Jordan blocks of $\gamma_*(A)$ with the same eigenvalue come
from two different summands of $A$, and Lemma~\ref{lem:sum}(b) completes the proof.
\end{proof}

\section{Programs}\label{sec:programs}

Two programs accompany this paper as ancillary files. They are written in Python, need no other packages, use exact arithmetic
and run for less than a minute each.

The program \file{verify.py} solves $A\cj U=UA^T$ as a system of linear equations for the real and imaginary parts of the entries of $U$. It checks
\eqref{eq:example}, Theorems~\ref{thm:main} and~\ref{thm:dimension} and \eqref{eq:explicit} for all $625$ matrices of order $2$ with entries in
$\{0,1,-1,i,-i\}$ and for $40$ matrices of order $3$ and $4$, and it constructs matrices $S$ as in Section~\ref{sec:cong} for $22$ matrices $A$.

The program \file{second\_check.py} shares no code with the first one. It uses that every matrix is consimilar to a real matrix \cite{HH}, and checks the
dimensions in Theorem~\ref{thm:dimension} for the $2254$ real Jordan forms of order at most $6$ with eigenvalues among $\pm1$, $\pm2$, $\pm i$, $\pm2i$,
$\pm1\pm i$ and $1\pm2i$. It also finds skew-Hermitian matrices in $\EE(A)$ in another way, from two eigenvectors.

No computation is used in the proofs.

\section{Questions}\label{sec:questions}

Theorem~\ref{thm:main} covers all square matrices, but Theorem~\ref{thm:congruence} only nonsingular ones. For
$A=\bigl(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\bigr)$ the matrices $S$ with $SAS^T=A^T$ are the matrices
$\bigl(\begin{smallmatrix}0&q\\1/q&0\end{smallmatrix}\bigr)$ with $q\ne0$, and all of them are involutions. For the zero matrix of
order $1$ this is not so. For which singular matrices $A$ are all $S$ with $SAS^T=A^T$ involutions, and for which are all $S$ with
$SAS^*=A^T$ coninvolutions?

Another question from \cite[Section 4.3]{Vermeer} is still open as far as we know. Suppose that $SAS^T=A^*$ for some nonsingular matrix
$S$. For which $A$ are all these $S$ coninvolutions? Vermeer shows that it is not enough that $A(A^{-1})^T$ is nonderogatory.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}